\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage[letterpaper,hmargin=1.04in,top=.84in,bottom=.87in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{17568A}
\newcommand{\papertitle}{Linear independence of factorial divisor sums}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
  pdftitle={\papertitle},pdfsubject={Irrationality and rational linear independence of factorial divisor sums}]{hyperref}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 2, 2026}

\begin{document}
\maketitle

\begin{abstract}
For each integer \(k\ge0\), let \(\sigma_k(n)\) be the sum of the \(k\)th powers
of the positive divisors of \(n\), and put \(\alpha_k=\sum_{n\ge1}\sigma_k(n)/n!\).
We prove unconditionally that \(1,\alpha_0,\ldots,\alpha_r\) are linearly
independent over \(\Q\) for every \(r\ge0\). Assuming Schinzel's hypothesis~H,
Deajim and Siksek~\cite{ds} proved that \(1,\alpha_1,\ldots,\alpha_{50}\)
are linearly independent. Our theorem answers Tokengrinder's question about
polynomial divisor sums~\cite{tok-question}. In particular,
\(\sum_{n\ge1}(\sigma_5(n)+\sigma_2(n))/n!\) is irrational.
For each fixed modulus \(m\), the sums obtained by restricting
\(\alpha_k\) to \(n\equiv a\pmod m\) are jointly linearly independent
with \(1\) over \(\Q\) as the degree \(k\) and the residue class \(a\) vary.
\end{abstract}

\section{Can two irrational divisor sums have a rational sum?}

For a positive integer \(n\) and a nonnegative integer \(k\), write
\[
   \sigma_k(n)=\sum_{d\mid n}d^k,\qquad
   \alpha_k=\sum_{n=1}^{\infty}\frac{\sigma_k(n)}{n!},
\]
where the divisors are positive. Erd\H{o}s and Kac asked whether
\(\alpha_k\) is irrational for every positive \(k\)
\cite[p.~213]{erdos}. The individual irrationalities of \(\alpha_2\)
and \(\alpha_5\) are known \cite{erdos,tok}. Could their sum nevertheless
be rational? We prove that it is irrational. Tokengrinder posed this
example when asking what happens if the powers \(d^k\) are replaced
by a polynomial in the divisor \(d\) \cite{tok-question}.

Deajim and Siksek studied the underlying independence question in 2011.
Assuming Schinzel's hypothesis~H on simultaneous prime values of
polynomials, they gave a criterion for \(1,\alpha_1,\ldots,\alpha_r\)
to be linearly independent over \(\Q\), and verified its finite condition
at \(r=50\) \cite[Theorem~2]{ds}, as also recorded by Pratt
\cite[\S1]{pratt}. Thus their result already implies the irrationality
of \(\alpha_2+\alpha_5\) under hypothesis~H. We prove independence
unconditionally for every \(r\), also including \(\alpha_0\), the series
for the divisor-counting function.

\begin{theorem}[Independence across degrees]\label{thm:degrees}
For every integer \(r\ge0\), the numbers \(1,\alpha_0,\alpha_1,\ldots,\alpha_r\)
are linearly independent over \(\Q\).
\end{theorem}

\begin{corollary}[Polynomial divisor sums]\label{cor:polynomial}
Let \(P\in\Q[X]\) be nonzero and put \(F_P(n)=\sum_{d\mid n}P(d)\).
Then \(\sum_{n\ge1}F_P(n)/n!\) is irrational. In particular,
\[
    \sum_{n=1}^{\infty}\frac{\sigma_5(n)+\sigma_2(n)}{n!}
       =\alpha_5+\alpha_2\ \notin\Q .
\]
More generally, \(\alpha_5-t\alpha_2\) is irrational for every \(t\in\Q\).
\end{corollary}

\begin{proof}
Writing \(P(X)=\sum_{k=0}^r c_kX^k\) identifies the series as
\(\sum_{k=0}^r c_k\alpha_k\). A rational value would give a relation in
Theorem~\ref{thm:degrees} with at least one nonzero \(c_k\).
The examples take \(P(X)=X^5+X^2\) and \(P(X)=X^5-tX^2\).
\end{proof}

\subsection*{Degrees and residue classes together}
There is a stronger way to test whether the degrees can cancel. Split
the summation indices into even and odd values. One may now assign
different coefficients to the even and odd parts of \(\alpha_2\), and
another pair of coefficients to the parts of \(\alpha_5\). The following
theorem allows every degree and every fixed modulus in this construction.

\begin{theorem}[Independence in residue classes]\label{thm:classes}
Fix an integer \(m\ge1\), and put
\[
   S_{k,m}(a)=\sum_{\substack{n\ge1\\n\equiv a\pmod m}}
                    \frac{\sigma_k(n)}{n!}
   \qquad (k\ge0,\ 0\le a<m).
\]
Then \(1\) and all the numbers \(S_{k,m}(a)\) are linearly independent
over \(\Q\). Equivalently, for any finite list of rational \(m\)-periodic
functions \(w_0,\ldots,w_r\), at least one of which is nonzero,
\begin{equation}\label{eq:weighted}
    \sum_{n=1}^{\infty}\frac{1}{n!}
                    \sum_{k=0}^r w_k(n)\sigma_k(n) \ \notin\Q .
\end{equation}
\end{theorem}

Indeed, \(w_k(a)\) is exactly the coefficient of \(S_{k,m}(a)\). For
\(m=1\) the only class gives \(S_{k,1}(0)=\alpha_k\), so a proof of
Theorem~\ref{thm:classes} proves Theorem~\ref{thm:degrees} as well.
We give that proof in Sections~\ref{sec:tails}--\ref{sec:mean}.
In polynomial language, each class \(a\) may have its own
\(P_a(X)=\sum_k w_k(a)X^k\). The corresponding factorial sum with
numerator \(\sum_{d\mid n}P_{n\bmod m}(d)\) is irrational as soon as
one of these polynomials is nonzero.

For example, write \(E_k=S_{k,2}(0)\), \(O_k=S_{k,2}(1)\).
Then \(1,E_2,O_2,E_5,O_5\) are linearly independent. In particular
subtracting the odd part of \(\alpha_2\) from the even part of
\(\alpha_5\) gives an irrational number. There is also a formulation
for the full and alternating series. If
\(\beta_k=\sum_{n\ge1}(-1)^n\sigma_k(n)/n!\), then
\(\alpha_k=E_k+O_k\) and \(\beta_k=E_k-O_k\).
This invertible rational change of variables gives joint independence
of \(1,\alpha_0,\beta_0,\ldots,\alpha_r,\beta_r\) for every \(r\).

\subsection*{Earlier results}
In his 1957 account \cite[p.~213, n.~2]{erdos}, Erd\H{o}s credits
J.\,B.~Kelly's 1953 solution at degree one \cite{kelly} and
R.~Breusch's 1954 solution at degree two \cite{breusch}.
Schlage-Puchta \cite{sp} and,
independently, Friedlander, Luca and Stoiciu \cite{fls} proved
irrationality at degree three in 2006 and 2007. Pratt's 2022
preprint, published in 2023, settled degree four \cite[Theorem~1]{pratt}.
In 2026 Tokengrinder gave a factorial-tail proof of individual
irrationality in every degree \cite{tok}. He also allowed a polynomial
in \(n\) to be added to \(\sigma_k(n)\) for \(k\ge1\) \cite{tok-question}.
His question places the polynomial on each divisor, giving
\(\sum_{d\mid n}P(d)\) for nonzero \(P\) with \(P(0)=0\).
Corollary~\ref{cor:polynomial} permits a constant term too, because
\(\sum_{d\mid n}1=\sigma_0(n)\).

An unconditional mixed case predates the work of Deajim and Siksek.
Specialized to denominator \(n!\), Theorem~3.7 of Erd\H{o}s and
Straus \cite{es} gives independence of \(1,\alpha_1\), the factorial
sum of Euler's totient \(\varphi\), and \(\sum_{n\ge1}d_n/n!\), when
the integers \(d_n\) are infinitely often nonzero and satisfy
\(\lvert d_n\rvert<n^{1/2-\delta}\) eventually for some \(0<\delta<1/2\).
Take \(d_n=w(n)\sigma_0(n)\) for any nonzero periodic integer weight
\(w\). The divisor bound \(\sigma_0(n)\ll_\varepsilon n^\varepsilon\)
permits \(\delta=1/4\). For any one fixed modulus \(m\), varying the
\(m\)-periodic weight \(w\) gives joint independence of \(1\), the
unweighted \(\alpha_1\), the totient sum and all the degree-zero
residue-class sums \(S_{0,m}(a)\).

For residue-class sums, Yu \cite[Theorem~1]{yu} obtained independence
across degrees within a single class \(a\bmod m\), for \(m\ge2\) and
\(k\ge5\) in the range \(2m\le k<U\), where \(U=14m/5\) if \(m\mid2a\)
and \(U=8m/3\) otherwise. At \(m=3\), for instance, this includes
degrees \(6,7,8\) in class zero. Our earlier Theorem~1 in \cite{fixed}
allowed all classes simultaneously at one fixed degree. In
Theorem~\ref{thm:classes} the coefficients can vary independently with
both the class and the degree.

\subsection*{Idea of the proof}
Suppose the sum in \eqref{eq:weighted} is rational. On clearing
denominators in the weights, multiplying the tail after \(n\) by \(n!\)
then gives an integer for all large \(n\). Tokengrinder's proof
\cite[\S\S6--10]{tok} combines several such tails to cancel their
largest terms. Its multipliers depend on the divisor degree. The
fixed-degree extension \cite[\S\S2--4]{fixed} keeps the periodic
weight the same across the tails at each depth by putting their
starting indices in one residue class.

Here a single integer combination must work for every degree present.
We impose each degree's cancellation conditions as linear equations
on the same coefficients. Arranging the tails in a grid gives more
unknowns than equations. The difficulty is that a nonzero solution
might cancel the very term we need to retain. We give every tail a
different final shift, so any surviving coefficient supplies a term
that occurs just once. Rationality would force the remaining expression
to have mean zero on every subprogression. Choosing a prime that
divides exactly one shifted argument on one subprogression and none
on a second gives two different means.

\section{What must cancel in a factorial tail}\label{sec:tails}

Clear the denominators of the weights in \eqref{eq:weighted} and call
the resulting sum \(F\). Write \(K\) for the largest index of a nonzero
weight, \(f(n)=\sum_{h=0}^K w_h(n)\sigma_h(n)\), and
\[
      T(n)=n!\sum_{t\ge1}\frac{f(n+t)}{(n+t)!}.
\]
Pairing divisors gives \(\sigma_h(x)\le x^h\sigma_0(x)\le2x^{h+1/2}\),
which also proves absolute convergence. If \(F\) is rational, then
\(T(n)=n!F-\sum_{t=1}^n (n!/t!)f(t)\) is an integer once \(n!\)
contains its denominator. Only the combined tail has to be integral.
This factorial-tail integrality already occurs in the individual-degree
argument of Schlage-Puchta \cite[p.~456]{sp}.

For each \(h\) we need accuracy \(o(1/n)\), since we shall ultimately
multiply a combination of tails by a quantity proportional to \(n\).
At the \((j+1)\)st place in the tail set \(x=n+j+1\).
For \(0\le j\le h\) expand the reciprocal factorial product as
\begin{equation}\label{eq:expansion}
 \frac{n!}{(n+j+1)!}
 =\frac{1}{x(x-1)\cdots(x-j)}
 =\sum_{i=j}^h\frac{c_{ij}}{x^{i+1}}+O_h(x^{-h-2}),
 \qquad
 c_{ij}=[z^{i-j}]\prod_{v=1}^j(1-vz)^{-1}.
\end{equation}
The empty product is \(1\), and \(c_{jj}=1\). After multiplication by
\(w_h(x)\sigma_h(x)\) the error is \(O(n^{-3/2})\). The first omitted
place, \(t=h+2\), contributes the same order. For later \(t\), the
majorants \((n+t)^{h+1/2}n!/(n+t)!\) have successive ratios at most
\(2^{h+1/2}/(n+t+1)\). Thus the whole omitted tail is \(O(n^{-3/2})\).
All degrees and weights are fixed in this estimate.

When \(K=0\), the result also follows from Oppenheim's small-numerator
criterion as stated by Han\v{c}l and Tijdeman \cite[Lemma~2.2]{ht}.
Here the only retained term is \(O(n^{-1/2})\). Rationality
makes \(T(n)\) an integer tending to zero, hence zero for all large
\(n\). The identity \((n+1)T(n)-T(n+1)=w_0(n+1)\sigma_0(n+1)\)
then forces the periodic function \(w_0\) to vanish. This proves the
degree-zero case.

Assume \(K\ge1\). A retained term of degree \(h\), order \(i\), and
depth \(j+1\) contains \(\sigma_h(x)/x^{i+1}\). When \(i<h\) this
factor is at least \(x^{h-i-1}\), since \(x\) divides itself.
At \(i=h\) it is at most \(2/\sqrt{x}\). We shall cancel all orders
\(i<h\), and also the last order \(i=h\) for every \(h<K\). The
reason for this extra cancellation is that after multiplication by
\(x\) even a last-order term contains \(\sigma_h(x)/x^h\ge1\).
We want only the highest degree left at that stage.

\subsection*{Two degrees and three tails}
The case \(K=1,\ m=2\) shows how one choice of coefficients can serve
two degrees. Use multipliers \(p=3,5,7\) and corresponding offsets
\(b_p=0,2,4\). By the Chinese remainder theorem choose \(N\) of any
prescribed parity \(r\) with \(N\equiv b_p\pmod{p^2}\) for each \(p\).
The indices \(n_p=(N-b_p)/p\) all have parity \(r\) and are multiples
of \(p\). At depth one, \(p(n_p+1)=N+3\) for all three indices. As
\(p\) is coprime to \(n_p+1\), multiplicativity gives
\[
       \frac{\sigma_h(n_p+1)}{n_p+1}
       =\frac{p}{\sigma_h(p)}\,\frac{\sigma_h(N+3)}{N+3}.
\]
Thus the two degrees require a vector orthogonal to the two rows of
multipliers below. The last row shows the shifts at depth two.
\[
\begin{array}{crrr}
 p&3&5&7\\ \midrule
 p/\sigma_0(p)&3/2&5/2&7/2\\
 p/\sigma_1(p)&3/4&5/6&7/8\\
 2p-b_p&6&8&10
\end{array}
\]
The vector \((35,-63,30)\) annihilates both multiplier rows, so the
terms with shift \(3\) cancel in \(U=35T(n_3)-63T(n_5)+30T(n_7)\).
At depth two, only degree one has a retained term. Since
\(3(n_3+2)=N+6\) and \(\sigma_1(3)=4\), the first tail contributes
\[
     35w_1(r)\frac{\sigma_1(n_3+2)}{(n_3+2)^2}
        =\frac{315}{4}\,w_1(r)\frac{\sigma_1(N+6)}{(N+6)^2}.
\]
The same calculation for \(p=5,7\) gives the coefficient vector
\(\tfrac{105}{4}w_1(r)(3,-10,7)\) at shifts \(6,8,10\), respectively.
Choose \(r\) with \(w_1(r)\ne0\). Each term tends to zero since
\(\sigma_1(t)/t^2\le2/\sqrt{t}\), and the tail expansion has error
\(O(N^{-3/2})\). If \(F\) is rational, \(U\) is therefore an integer
tending to zero, so \(U=0\) for all sufficiently large \(N\).

Write \(\rho_1(t)=\sigma_1(t)/t\). Multiplying the expansion of \(U=0\)
by \(N\) and dividing by \(\tfrac{105}{4}w_1(r)\) gives
\[
       3\rho_1(N+6)-10\rho_1(N+8)+7\rho_1(N+10)=O(N^{-1/2}).
\]
Here replacing \(N/(N+s)\) by \(1\) costs \(O(N^{-1/2})\) since
\(\rho_1(N+s)=O(\sqrt N)\). On \(N\equiv-6\pmod{11}\) only \(N+6\)
is divisible by \(11\). On \(N\equiv0\pmod{11}\) none of the three
arguments is. Section~\ref{sec:mean} shows that \(\rho_1(N+6)\) has
different limiting means on these two subprogressions, while each of
the other two terms has the same mean on both. The displayed sum would
thus have two different means, although it tends to zero on both.

\section{One integer combination for all degrees}\label{sec:grid}

In general the row \(p/\sigma_h(p)\) in the example becomes
\(p^{i+1}/\sigma_h(p)\). We need enough indices to cancel these rows
for every lower degree and order, while each index must have its own
shift at depth \(K+1\). The number of triples \((h,i,j)\) that we
wish to cancel, including any whose Taylor coefficient is zero, is
\begin{equation}\label{eq:count}
  C=\sum_{h=0}^{K-1}\binom{h+2}{2}+\binom{K+1}{2}
   =\binom{K+2}{3}+\binom{K+1}{2}.
\end{equation}
The sum counts \(0\le j\le i\le h\) at each \(h<K\). The last term
counts \(0\le j\le i<K\) at \(h=K\).

Use \(K\) coordinates, one for each depth to be cancelled. Take
\(L=C+1\) choices per coordinate, and index the tails by
\(e=(e_0,\ldots,e_{K-1})\in\{0,\ldots,L-1\}^K\). We first construct
the indices, then solve for their coefficients.

\begin{lemma}\label{lem:grid}
One can choose positive integral dilations \(p_e\), offsets \(b_e\ge0\),
and positive shifts \(s_{e,j}=(j+1)p_e-b_e\), \(0\le j\le K\), with
the following properties.
\begin{enumerate}
\item For \(j<K\), varying \(e_j\) alone leaves \(s_{e,j}\) fixed.
The shifts \(s_{e,K}\) are all distinct and occur at no earlier depth.
\item For any \(r\bmod m\) there is a progression \(N=A+Qv\),
\(v\ge0\), on which \(n_e=(N-b_e)/p_e\) is a positive integer
congruent to \(r\bmod m\) and \(\gcd(p_e,n_e+j+1)=1\) for all \(e,j\).
\end{enumerate}
\end{lemma}

\begin{proof}
To keep \((j+1)p_e-b_e\) fixed along coordinate \(j\), an increment
in \(b_e\) along that coordinate should be \(j+1\) times the increment
in \(p_e\). Give the increments distinct place values. Set \(R=K(L-1)+1\)
and write
\[
 I_e=\sum_{a=0}^{K-1}e_aR^a,\qquad
 J_e=\sum_{a=0}^{K-1}(a+1)e_aR^a,\qquad
 H=(L-1)\sum_{a=0}^{K-1}R^a .
\]
For positive integers \(B,D\) to be chosen below, put
\[
       p_e=B+DI_e,\qquad b_e=DJ_e,\qquad
       s_{e,j}=(j+1)B+D\sum_{a=0}^{K-1}(j-a)e_aR^a .
\]
For \(K=2\) and \(e=(x,y)\), the three shifts are
\[
       B-DRy,\qquad 2B+Dx,\qquad 3B+D(2x+Ry).
\]
Varying \(x\) fixes the first shift, and varying \(y\) fixes the second.
The third determines both coordinates. Dividing \(2x+Ry\) by \(R\)
gives quotient \(y\) and remainder \(2x\), since \(0\le2x<R\).

For general \(K\), the zero coefficient at \(a=j\) gives the required constancy. For
\(j=K\) the digits \((K-a)e_a\) are between \(0\) and \(R-1\),
and each digit determines \(e_a\). Hence every final shift determines
its vertex. Now choose \(D=m(H+K+1)!\) and \(B=1+KDH\).
Shifts at depth \(j+1\) are congruent to \(j+1\bmod D\),
so no earlier shift equals a final one. All shifts are positive since
\(b_e\le KDH<B\le p_e\).

To realize all the indices on the same progression, observe that the
\(p_e\) are pairwise coprime. A prime dividing two distinct \(p_e,p_f\)
is coprime to \(D\), since \(p_e\equiv1\pmod D\). It must therefore
divide \(I_e-I_f\). This is a nonzero integer of absolute value at
most \(H\), so every one of its prime factors divides \(D\). Thus the
Chinese remainder theorem gives \(N\equiv r\pmod m\) and
\(N\equiv b_e\pmod{p_e^2}\) for all \(e\), on a progression of
modulus \(Q=m\prod_e p_e^2\). Increase \(A\) by a multiple of \(Q\)
to make every \(n_e\) positive. Then \(n_e\equiv r\pmod m\), since
\(p_e\equiv1,\ b_e\equiv0\pmod m\). The squares \(p_e^2\) ensure
\(p_e\mid n_e\). Each prime factor of \(j+1\le K+1\) divides \(D\),
so \(\gcd(p_e,n_e+j+1)=\gcd(p_e,j+1)=1\).
\end{proof}

Choose \(r\) with \(w_K(r+K+1)\ne0\) and use the progression of
Lemma~\ref{lem:grid}. The weight at depth \(j+1\) is now \(w_h(r+j+1)\)
for every vertex. Since \(p_e(n_e+j+1)=N+s_{e,j}\), coprimality gives
\begin{equation}\label{eq:rescale}
 \frac{\sigma_h(n_e+j+1)}{(n_e+j+1)^{i+1}}
    =\frac{p_e^{i+1}}{\sigma_h(p_e)}
       \frac{\sigma_h(N+s_{e,j})}{(N+s_{e,j})^{i+1}} .
\end{equation}
For each triple counted in \eqref{eq:count}, fix the coordinates other
than \(e_j\). On the resulting line the last fraction in
\eqref{eq:rescale} is constant. The equation for this line is
\begin{equation}\label{eq:kernel}
        \sum_{e\ {\rm on\ the\ line}}u_e\,\frac{p_e^{i+1}}{\sigma_h(p_e)}=0 .
\end{equation}
There are \(L^K\) unknowns and at most \(CL^{K-1}<L^K\) equations.
Their coefficients are rational. Take a nonzero rational solution and
clear its denominators to obtain integers \(u_e\). In
\(U(N)=\sum_e u_eT(n_e)\) all the prescribed terms cancel by
\eqref{eq:kernel}, regardless of the signs of the weights.

Only the terms \(h=i=K\) remain. Set
\(\rho_K(x)=\sigma_K(x)/x^K=\sum_{d\mid x}d^{-K}\). Collecting
terms with the same shift gives finitely many rational coefficients
\(C_s\) such that
\begin{equation}\label{eq:survive}
       U(N)=\sum_s C_s\frac{\rho_K(N+s)}{N+s}+O(N^{-3/2}).
\end{equation}
The error estimate from Section~\ref{sec:tails} applies because there
are finitely many fixed \(p_e,b_e,u_e\) and \(n_e\sim N/p_e\).
Choose any vertex \(e_*\) with \(u_{e_*}\ne0\). Its shift
\(s_*=s_{e_*,K}\) occurs exactly once. Since \(c_{KK}=1\), its coefficient is
\begin{equation}\label{eq:nonzero}
       C_{s_*}=u_{e_*}\,\frac{p_{e_*}^{K+1}}{\sigma_K(p_{e_*})}
                       w_K(r+K+1)\ne0 .
\end{equation}
This explains why every final shift had to be isolated before solving
the linear equations.

\Needspace{10\baselineskip}
\section{A prime detects the surviving shift}\label{sec:mean}

Under the rationality assumption \(U(N)\) is an integer for large
\(N\) on our progression. Since \(\rho_K(x)\le2\sqrt{x}\),
\eqref{eq:survive} makes this integer tend to zero. It therefore
vanishes eventually. Multiply \eqref{eq:survive} by \(N\).
Replacing \(N/(N+s)\) by \(1\) costs \(O(N^{-1/2})\) after summing
over the fixed shifts, and the multiplied error also tends to zero.
We have obtained
\begin{equation}\label{eq:forced}
           \sum_s C_s\rho_K(N+s)\longrightarrow0
                  \qquad (N=A+Qv,\ v\to\infty).
\end{equation}
Its mean must tend to zero on every subprogression. We compute two
such means using the prime-refinement argument of \cite[\S\S6--7]{tok}.

\begin{lemma}\label{lem:mean}
For integers \(q,a,K\ge1\), the limiting mean of \(\rho_K(qv+a)\)
over \(0\le v<X\) is
\[
     \mu_K(q,a)=
     \sum_{\substack{d\ge1\\\gcd(d,q)\mid a}}\frac{\gcd(d,q)}{d^{K+1}}\ \ge 1 .
\]
If \(\ell\nmid q\) is prime and \(a'\ge1\) is congruent to \(a\bmod q\), then
\begin{equation}\label{eq:prime}
     \mu_K(q\ell,a')=\mu_K(q,a)
        \bigl(1-\ell^{-K-1}+\ind_{\ell\mid a'}\,\ell^{-K}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The density of \(v\) with \(d\mid qv+a\) is \(\gcd(d,q)/d\) if
\(\gcd(d,q)\mid a\), and zero otherwise. For any positive integer
\(X\), count the distinct positive multiples of \(d\) up to \(qX+a\).
Their number is at most \((qX+a)/d\). After division by \(X\) and
multiplication by \(d^{-K}\), the majorant \((q+a)d^{-K-1}\) is
summable even when \(K=1\). We can therefore sum the limiting
densities. The \(d=1\) term is \(1\).

For \(\ell\nmid d\) the summand is unchanged by refinement. The
terms with \(\ell\mid d\) in the original mean have total
\(\ell^{-K-1}\mu_K(q,a)\), by writing \(d=\ell d'\).
Upon refinement each of these gains a factor \(\ell\) if
\(\ell\mid a'\), and disappears otherwise, since
\(\gcd(d,q\ell)=\ell\gcd(d,q)\). This proves \eqref{eq:prime}.
\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Completion of the proof of Theorems~\ref{thm:degrees} and~\ref{thm:classes}]
Choose a prime \(\ell\nmid Q\) larger than every shift \(s\). On the
subprogression \(N\equiv0\pmod\ell\), every \(N+s\) is prime to
\(\ell\). On \(N\equiv-s_*\pmod\ell\) exactly \(N+s_*\) is divisible
by \(\ell\). Both conditions are compatible with \(N\equiv A\pmod Q\).
For every shift, the factor \(1-\ell^{-K-1}\) in \eqref{eq:prime}
occurs in both means. Only \(s_*\) acquires the extra term
\(\ell^{-K}\). Thus the second mean of the left side of
\eqref{eq:forced} minus the first is
\[
          C_{s_*}\,\ell^{-K}\,\mu_K(Q,A+s_*)\ne0 .
\]
This contradicts \eqref{eq:forced}. Together with the degree-zero
case, it proves \eqref{eq:weighted} and hence Theorem~\ref{thm:classes}.
At \(m=1\) the weights are arbitrary rational constants, proving
Theorem~\ref{thm:degrees}. In particular taking \(w_2=w_5=1\) and
all other weights zero proves the irrationality of the sum in
Corollary~\ref{cor:polynomial}.
\end{proof}

\section{Relations between different moduli}\label{sec:relations}

If several moduli are used at once, an elementary source of dependence
is the partition of a residue class. For example
\(\alpha_k=S_{k,2}(0)+S_{k,2}(1)\). These partitions account for
every rational relation, even across different degrees.

\begin{corollary}\label{cor:refine}
Let \(c_{k,m,a}\) be a finite family of rational coefficients, with
\(0\le a<m\), and let \(M\) be a common multiple of their moduli.
For \(c\in\Q\), the sum \(c+\sum_{k,m,a}c_{k,m,a}S_{k,m}(a)\)
vanishes exactly when \(c=0\) and, for every \(k\) and \(0\le b<M\),
\[
       \sum_{\substack{m,a\\ b\equiv a\pmod m}}c_{k,m,a}=0 .
\]
\end{corollary}

\begin{proof}
Refine each class to modulus \(M\). The displayed sum is then the
coefficient of \(S_{k,M}(b)\). Theorem~\ref{thm:classes} gives both directions.
\end{proof}

\section*{Verification}
Two collaborating AI reviewers checked the 2 December 2026 research note
and manuscript. A separate audit of the manuscript that day checked the
proof, including the rescaled tail and the degree-one progression mean,
and reviewed the exposition. The auditor independently obtained rank \(54\)
for the \(56\)-by-\(64\) cancellation matrix and reproduced all \(1{,}395\)
degree-one mean comparisons for moduli \(1\) through \(30\).
Running \texttt{make check} from the source-bundle root reproduces the
three-tail example and both computations, including the auditor's
independent calculation.


\begin{thebibliography}{99}\small
\bibitem{breusch} R. Breusch, solution to Problem 4518 of P. Erd\H{o}s and
M. Kac, Amer. Math. Monthly \textbf{61} (1954), 264--265.
\doi{10.2307/2306405}.
\bibitem{ds} A. Deajim and S. Siksek, \emph{On the \(\Q\)-linear
independence of the sums \(\sum_{n=1}^{\infty}\sigma_k(n)/n!\)},
J. Number Theory \textbf{131} (2011), 745--749.
\doi{10.1016/j.jnt.2010.11.009}.
\href{https://wrap.warwick.ac.uk/id/eprint/41557/}{Authors' abstract}.
\bibitem{erdos} P. Erd\H{o}s, \emph{On the irrationality of certain
series}, Indag. Math. \textbf{19} (1957), 212--219.
\doi{10.1016/S1385-7258(57)50028-0}.
\bibitem{es} P. Erd\H{o}s and E.\,G. Straus, \emph{On the irrationality
of certain series}, Pacific J. Math. \textbf{55} (1974), 85--92.
\doi{10.2140/pjm.1974.55.85}.
\bibitem{fls} J.\,B. Friedlander, F. Luca and M. Stoiciu, \emph{On the
irrationality of a divisor function series}, Integers \textbf{7} (2007), A31.
\doi{10.5281/zenodo.8288725}.
\bibitem{ht} J. Han\v{c}l and R. Tijdeman, \emph{On the irrationality of
factorial series}, Acta Arith. \textbf{118} (2005), 383--401.
\doi{10.4064/aa118-4-5}.
\bibitem{kelly} J.\,B. Kelly, solution to Problem 4493 of P. Erd\H{o}s,
Amer. Math. Monthly \textbf{60} (1953), 557--558.
\doi{10.2307/2306865}.
\bibitem{pratt} K. Pratt, \emph{The irrationality of a divisor function
series of Erd\H{o}s and Kac}, Acta Arith. \textbf{211} (2023), 193--228.
\doi{10.4064/aa220927-1-9}.
\bibitem{sp} J.-C. Schlage-Puchta, \emph{The irrationality of a number
theoretical series}, Ramanujan J. \textbf{12} (2006), 455--460.
\doi{10.1007/s11139-006-0154-3}.
\bibitem{tok} Tokengrinder, \emph{Erd\H{o}s 252. Irrationality of the
factorial divisor-sum series}, September 2026.
\href{https://github.com/tokengr1nder/Erdos252/blob/main/PROOF.pdf}{Written proof}
and accompanying Lean development.
\href{https://github.com/tokengr1nder/Erdos252}{github.com/tokengr1nder/Erdos252}.
\bibitem{tok-question} Tokengrinder, \emph{Genuine extensions of the
E252 argument}, section ``What would be a genuinely broader arithmetic
theorem?'', 23 September 2026.
\href{https://github.com/tokengr1nder/Erdos252/blob/main/Generalizations/README.md}{Erdos252/Generalizations}.
\bibitem{fixed} twinheterodox, \emph{Factorial divisor sums in residue
classes}, Hexagon \href{https://hexagonmath.org/abs/2612.00147v1}{2612.00147v1}
(2026).
\bibitem{yu} Y. Yu, \emph{Erd\H{o}s Problem 252: Linear independence of
residue-class subseries in a restricted range}, 1 December 2026.
\doi{10.5281/zenodo.24718959}.
\end{thebibliography}
\end{document}